\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Gale--Shapley Deferred Acceptance, Stability, Proposing-Side Optimality, and the Lattice of Stable Matchings in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 24, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{StableMatching.lean}, namespace \texttt{StableMatching}) of two-sided strict-preference matching theory on finite markets of size $n$. Building directly from elementary finite bijection combinatorics on $\mathrm{Fin}\,n$ with zero Mathlib or external imports, we machine-check: (i) strict-preference markets, bijective matchings, blocking pairs, stability, and market duality; (ii) the opposition-of-interests equivalence showing that proposer weak dominance coincides with reversed receiver weak dominance on stable matchings; (iii) a computable Gale--Shapley Deferred Acceptance algorithm (\texttt{deferredAcceptance}, \texttt{gsMatching}) proved to terminate via the strict rank-sum measure $n^2 - \sum_{p} \mathrm{nextIdx}(p)$ and to output a bijection; (iv) the Gale--Shapley existence theorem (\texttt{gs\_isStable}), valid-partner non-rejection and proposing-side optimality (\texttt{gs\_proposer\_optimal}, \texttt{gs\_best\_valid\_partner}), receiving-side pessimality (\texttt{gs\_receiver\_pessimal}), dual receiver-proposing optimality, and the uniqueness criterion; and (v) the Conway--Knuth bounded distributive lattice theorem proving that the pointwise proposer-join and proposer-meet of any two stable matchings are bijective, stable (\texttt{join\_isStable}, \texttt{meet\_isStable}), and satisfy both distributive lattice laws with top element \texttt{gsMatching} and bottom element \texttt{receiverOptimal\-Matching}. All 26 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}
Two-sided stable matching theory, initiated by Gale and Shapley \cite{gale1962}, establishes that every finite one-to-one matching market with strict preferences admits a stable matching and that the Deferred Acceptance algorithm computes one which is simultaneously optimal for every proposing agent and pessimal for every receiving agent. John Conway observed (first published by Knuth \cite{knuth1976}, and developed further in \cite{blair1988,gusfield1989,roth1990}) that the set of all stable matchings of a fixed market carries a rich algebraic structure: ordered by unanimous proposing-side preference, it forms a finite bounded distributive lattice whose join and meet are computed pointwise by choosing each proposer's more-preferred or less-preferred partner.

This paper accompanies a single-file Lean~4.37.1 formalization (\texttt{StableMatching.lean}, namespace \texttt{StableMatching}) written entirely in Lean~4 Core without Mathlib or external libraries. Every theorem is machine-checked directly by the Lean~4.37.1 kernel \cite{moura2021}; the verbatim verification output and \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Finite Bijections, Markets, Matchings, and Duality}

To remain completely dependency-free, Section~1 of \texttt{StableMatching.lean} builds finite search (\texttt{findFin}), transpositions (\texttt{swapFin}), finite sums (\texttt{finSum}), and the finite pigeonhole equivalences on $\mathrm{Fin}\,n$:

\begin{lemma}[Finite Bijection Principle on $\mathrm{Fin}\,n$]
For every $n \in \mathbb{N}$ and every function $f : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$:
\begin{enumerate}
\item If $f$ is injective, then $f$ is surjective (\texttt{fin\_inj\_imp\_surj}) and admits a computable two-sided inverse $\mathrm{finInv}(f) : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ (\texttt{finInv\_left}, \texttt{finInv\_right}).
\item If $f$ is surjective, then $f$ is injective (\texttt{fin\_surj\_imp\_inj}).
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), proceed by induction on $n$. In the step $n+1$, compose $f$ with the transposition swapping $f(n)$ and $n$ so that the resulting injective map fixes $n$ and therefore restricts to an injective map on $\mathrm{Fin}\,n$; surjectivity follows from the induction hypothesis and involutivity of transpositions. The inverse \texttt{finInv} searches $\mathrm{Fin}\,n$ via \texttt{findFin}. For (2), \texttt{findFin} constructs an injective right inverse $g$, which is surjective by (1), forcing $f$ to be injective.
\end{proof}

\begin{definition}[Two-Sided Market, Matching, Blocking Pairs, and Stability]
A \emph{market} $M : \mathrm{Market}\,n$ consists of:
\begin{itemize}
\item proposer rankings $\mathrm{rankP}_p : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ and inverse preference lists $\mathrm{prefP}_p : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ satisfying $\mathrm{rankP}_p(\mathrm{prefP}_p(k)) = k$ and $\mathrm{prefP}_p(\mathrm{rankP}_p(r)) = r$;
\item injective receiver rankings $\mathrm{rankR}_r : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ (\texttt{rankR\_inj}).
\end{itemize}
Smaller rank values denote strictly higher preference: $p$ strictly prefers $r_1$ to $r_2$ (\texttt{PrefersP}) iff $\mathrm{rankP}_p(r_1) < \mathrm{rankP}_p(r_2)$, and weakly prefers $r_1$ to $r_2$ (\texttt{WeakPrefersP}) iff $\mathrm{rankP}_p(r_1) \le \mathrm{rankP}_p(r_2)$; receiver strict and weak preferences (\texttt{PrefersR}, \texttt{WeakPrefersR}) are defined analogously via $\mathrm{rankR}_r$. Using \texttt{finInv}, receiver preference lists $\mathrm{prefR}_r$ yield the \emph{dual market} $M^{\mathrm{dual}}$ (\texttt{Market.dual}) swapping proposers and receivers.

A \emph{matching} $\mu : \mathrm{Matching}\,n$ is a bijection $(\mu.\mathrm{toR}, \mu.\mathrm{toP})$ between proposers and receivers with two-sided inverse proofs (\texttt{Matching.ofInj} builds a matching from any injective map $\mathrm{Fin}\,n \to \mathrm{Fin}\,n$, and $\mu^{\mathrm{symm}}$ swaps the two maps). A pair $(p, r)$ \emph{blocks} $\mu$ (\texttt{Blocks M $\mu$ p r}) if
\[
\mathrm{PrefersP}_M(p, r, \mu.\mathrm{toR}(p)) \quad\text{and}\quad \mathrm{PrefersR}_M(r, p, \mu.\mathrm{toP}(r)).
\]
The matching $\mu$ is \emph{stable} (\texttt{IsStable M $\mu$}) if no pair $(p, r)$ blocks $\mu$. By symmetry of conjunction, $\mathrm{IsStable}(M^{\mathrm{dual}}, \mu^{\mathrm{symm}}) \iff \mathrm{IsStable}(M, \mu)$ (\texttt{isStable\_dual\_iff}).
\end{definition}

Define the unanimous proposing-side weak dominance relation $\mu_1 \le_P \mu_2$ (\texttt{LeP M $\mu_1$ $\mu_2$}) by $\forall p,\, \mathrm{WeakPrefersP}_M(p, \mu_2.\mathrm{toR}(p), \mu_1.\mathrm{toR}(p))$, and analogously $\mu_1 \le_R \mu_2$ (\texttt{LeR M $\mu_1$ $\mu_2$}) on the receiving side. Because preferences are strict, $\le_P$ is a partial order on $\mathrm{Matching}\,n$ (\texttt{leP\_refl}, \texttt{leP\_trans}, \texttt{leP\_antisymm}).

\begin{theorem}[Opposition of Interests \cite{knuth1976,roth1990}]
Let $\mu_1, \mu_2 : \mathrm{Matching}\,n$.
\begin{enumerate}
\item If $\mu_2$ is stable and $\mu_2 \le_P \mu_1$, then $\mu_1 \le_R \mu_2$ (\texttt{opposition\_of\_interests}).
\item If both $\mu_1$ and $\mu_2$ are stable, then $\mu_2 \le_P \mu_1 \iff \mu_1 \le_R \mu_2$ (\texttt{opposition\_of\_interests\_iff}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), fix any receiver $r$ and set $p_1 = \mu_1.\mathrm{toP}(r)$ and $p_2 = \mu_2.\mathrm{toP}(r)$. If $p_1 = p_2$ the inequality is trivial. Otherwise $\mu_2.\mathrm{toR}(p_1) \ne r = \mu_1.\mathrm{toR}(p_1)$; since $\mu_2 \le_P \mu_1$, proposer $p_1$ strictly prefers $r$ to $\mu_2.\mathrm{toR}(p_1)$. Stability of $\mu_2$ forbids $(p_1, r)$ from blocking $\mu_2$, so $r$ cannot strictly prefer $p_1$ to $p_2$, giving $\mathrm{WeakPrefersR}_M(r, p_2, p_1)$. Part (2) applies (1) to $M^{\mathrm{dual}}$ and $\mu_1^{\mathrm{symm}}, \mu_2^{\mathrm{symm}}$.
\end{proof}

\section{Computable Gale--Shapley Deferred Acceptance}

The algorithm state $s : \mathrm{GSState}\,n$ stores the next proposal index $\mathrm{nextIdx} : \mathrm{Fin}\,n \to \mathbb{N}$ together with partial engagement maps $\mathrm{matchP}, \mathrm{matchR} : \mathrm{Fin}\,n \to \mathrm{Option}(\mathrm{Fin}\,n)$. Beginning at \texttt{initState} ($\mathrm{nextIdx} \equiv 0$, all agents unmatched), each iteration \texttt{gsStep} selects the least unmatched proposer $p$ via \texttt{findFin}, increments $\mathrm{nextIdx}(p)$ by $1$, and proposes to $r_0 = \mathrm{prefP}_p(\mathrm{nextIdx}(p))$. Receiver $r_0$ accepts $p$ if unmatched or if $\mathrm{PrefersR}_M(r_0, p, p_0)$ against her current partner $p_0$ (freeing $p_0$), and otherwise rejects $p$.

Rather than proving stability and proposer optimality in separate passes over execution traces, we bundle all six properties into a single inductive invariant \texttt{GSInv M s}:
\begin{enumerate}
\item $\forall p,\, s.\mathrm{nextIdx}(p) \le n$;
\item $s.\mathrm{matchP}(p) = \mathrm{some}\,r \iff s.\mathrm{matchR}(r) = \mathrm{some}\,p$ (\texttt{symm\_P}, \texttt{symm\_R});
\item if $s.\mathrm{matchP}(p) = \mathrm{some}\,r$, then $\mathrm{rankP}_p(r) + 1 = s.\mathrm{nextIdx}(p)$ (\texttt{matched\_rank});
\item (\emph{Rejection optimality}) if $\mathrm{rankP}_p(r) < s.\mathrm{nextIdx}(p)$ and $s.\mathrm{matchP}(p) \ne \mathrm{some}\,r$, then $s.\mathrm{matchR}(r) = \mathrm{some}\,p'$ for some $p'$ with $\mathrm{PrefersR}_M(r, p', p)$ (\texttt{rejected\_better});
\item (\emph{Non-rejection of valid partners}) for every stable matching $\mu$ and every proposer $p$, if $\mathrm{rankP}_p(\mu.\mathrm{toR}(p)) < s.\mathrm{nextIdx}(p)$, then $s.\mathrm{matchP}(p) = \mathrm{some}(\mu.\mathrm{toR}(p))$ (\texttt{no\_stable\_\allowbreak rejected}).
\end{enumerate}

\begin{lemma}[Termination Invariant and Measure Decrease]
Suppose $s$ satisfies \texttt{GSInv M s} and proposer $p$ is unmatched ($s.\mathrm{matchP}(p) = \mathrm{none}$).
\begin{enumerate}
\item Necessarily $s.\mathrm{nextIdx}(p) < n$ (\texttt{free\_nextIdx\_lt}).
\item The single step $s' = \mathrm{gsStep}(M, s, p)$ preserves \texttt{GSInv} (\texttt{gsStep\_inv}) and strictly decreases the rank-sum measure $\Phi(s) := n^2 - \sum_{q \in \mathrm{Fin}\,n} s.\mathrm{nextIdx}(q)$ (\texttt{gsStep\_measure\_lt}).
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), if $s.\mathrm{nextIdx}(p) = n$, then $p$ has proposed to and been rejected by all $n$ receivers. By \texttt{rejected\_better}, every receiver $r$ is currently matched to some proposer $g(r)$. By \texttt{symm\_R}, $g : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ is injective, hence surjective by \texttt{fin\_inj\_imp\_surj}, so $p = g(r)$ is matched to some $r$, contradicting $s.\mathrm{matchP}(p) = \mathrm{none}$.

For (2), receivers only weakly improve their partners in a step (\texttt{gsStep\_receiver\_monotone}), preserving \texttt{rejected\_better} for all previously rejected pairs. For \texttt{no\_stable\_rejected}, suppose a stable matching $\mu$ had its partner newly rejected in this step:
\begin{itemize}
\item If $r_0$ drops $p_0 = \mu.\mathrm{toP}(r_0)$ for $p$, then since $p$ was free before the step, \texttt{no\_stable\_rejected} at $s$ gives $\mathrm{rankP}_p(r_0) = s.\mathrm{nextIdx}(p) \le \mathrm{rankP}_p(\mu.\mathrm{toR}(p))$, and $p \ne p_0$ forces strict inequality; thus $(p, r_0)$ blocks $\mu$.
\item If $r_0$ rejects $p = \mu.\mathrm{toP}(r_0)$ in favor of $p_0$, then $p_0$ was matched to $r_0 \ne \mu.\mathrm{toR}(p_0)$ at $s$, so \texttt{no\_stable\_rejected} and \texttt{matched\_rank} give $\mathrm{rankP}_{p_0}(r_0) + 1 = s.\mathrm{nextIdx}(p_0) \le \mathrm{rankP}_{p_0}(\mu.\mathrm{toR}(p_0))$; thus $(p_0, r_0)$ blocks $\mu$.
\end{itemize}
Finally, $\mathrm{nextIdx}$ increases by $1$ at $p$ and is unchanged elsewhere, while remaining bounded above by $n$, so $\Phi(s') < \Phi(s)$ by \texttt{finSum\_lt\_of\_pointwise} and \texttt{finSum\_const}.
\end{proof}

Well-founded recursion on $\Phi(s)$ defines the computable function \texttt{gsLoop}, yielding the terminal state \texttt{deferredAcceptance M} where every proposer is matched (\texttt{deferredAcceptance\_allMatched}) and \texttt{GSInv} holds (\texttt{deferredAcceptance\_inv}). By \texttt{symm\_P}, the resulting proposer-to-receiver map \texttt{gsToR M} is injective and thus yields a bijection $\mathrm{gsMatching}\,M : \mathrm{Matching}\,n$ via \texttt{Matching.ofInj}.

\section{Stability, Optimality, Pessimality, and Uniqueness}

\begin{theorem}[Gale--Shapley Existence, Optimality, and Pessimality \cite{gale1962}]
For every market $M : \mathrm{Market}\,n$:
\begin{enumerate}
\item \textbf{Existence / Stability:} $\mathrm{gsMatching}\,M$ is stable (\texttt{gs\_isStable}).
\item \textbf{Proposing-Side Optimality:} For every stable matching $\mu$, $\mu \le_P \mathrm{gsMatching}\,M$ (\texttt{gs\_proposer\_\allowbreak optimal}). Equivalently, $\mathrm{gsMatching}\,M$ assigns each proposer $p$ their most preferred valid partner (\texttt{gs\_best\_\allowbreak valid\_partner}).
\item \textbf{Receiving-Side Pessimality:} For every stable matching $\mu$, $\mathrm{gsMatching}\,M \le_R \mu$ (\texttt{gs\_receiver\_\allowbreak pessimal}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), if $(p, r)$ blocked $\mathrm{gsMatching}\,M$, then
\[
\mathrm{rankP}_p(r) < \mathrm{rankP}_p((\mathrm{gsMatching}\,M).\mathrm{toR}(p)) < \mathrm{nextIdx}(p)
\]
with $r \ne (\mathrm{gsMatching}\,M).\mathrm{toR}(p)$. By \texttt{rejected\_better}, $r$ holds a partner strictly preferred to $p$, contradicting blocking. For (2), if $(\mathrm{gsMatching}\,M).\mathrm{toR}(p) \ne \mu.\mathrm{toR}(p)$, the contrapositive of \texttt{no\_stable\_rejected} yields
\[
\mathrm{rankP}_p((\mathrm{gsMatching}\,M).\mathrm{toR}(p)) + 1 = \mathrm{nextIdx}(p) \le \mathrm{rankP}_p(\mu.\mathrm{toR}(p)).
\]
Part (3) is immediate from (2) and \texttt{opposition\_of\_interests}.
\end{proof}

By market duality, defining $\mathrm{receiverOptimalMatching}\,M := (\mathrm{gsMatching}\,M^{\mathrm{dual}})^{\mathrm{symm}}$ immediately yields a stable matching (\texttt{receiverOptimal\_\allowbreak isStable}) that is both receiver-optimal (\texttt{receiverOptimal\_\allowbreak is\_receiver\_optimal}) and proposer-pessimal (\texttt{receiverOptimal\_\allowbreak is\_proposer\_pessimal}).

\begin{corollary}[Uniqueness Criterion]
A market $M$ has a unique stable matching if and only if
\[
\mathrm{gsMatching}\,M = \mathrm{receiverOptimalMatching}\,M
\]
(\texttt{unique\_stable\_iff\_gs\_eq\_dual}).
\end{corollary}
\begin{proof}
If stable matchings are unique, the two stable extremes coincide. Conversely, if they coincide, every stable matching $\mu$ satisfies
\[
\mathrm{receiverOptimalMatching}\,M \le_P \mu \le_P \mathrm{gsMatching}\,M,
\]
forcing $\mu = \mathrm{gsMatching}\,M$ by antisymmetry (\texttt{leP\_antisymm}).
\end{proof}

\section{The Conway--Knuth Distributive Lattice of Stable Matchings}

Given two stable matchings $\mu_1, \mu_2$ of $M$, define for each proposer $p \in \mathrm{Fin}\,n$ and receiver $r \in \mathrm{Fin}\,n$:
\begin{align*}
\mathrm{joinFun}_M(\mu_1, \mu_2)(p) &:= \begin{cases} \mu_1.\mathrm{toR}(p) & \text{if } \mathrm{rankP}_p(\mu_1.\mathrm{toR}(p)) \le \mathrm{rankP}_p(\mu_2.\mathrm{toR}(p)), \\ \mu_2.\mathrm{toR}(p) & \text{otherwise,} \end{cases}\\
\mathrm{meetFun}_M(\mu_1, \mu_2)(p) &:= \begin{cases} \mu_2.\mathrm{toR}(p) & \text{if } \mathrm{rankP}_p(\mu_1.\mathrm{toR}(p)) \le \mathrm{rankP}_p(\mu_2.\mathrm{toR}(p)), \\ \mu_1.\mathrm{toR}(p) & \text{otherwise,} \end{cases}\\
\mathrm{joinR}_M(\mu_1, \mu_2)(r) &:= \begin{cases} \mu_2.\mathrm{toP}(r) & \text{if } \mathrm{rankR}_r(\mu_1.\mathrm{toP}(r)) \le \mathrm{rankR}_r(\mu_2.\mathrm{toP}(r)), \\ \mu_1.\mathrm{toP}(r) & \text{otherwise,} \end{cases}\\
\mathrm{meetR}_M(\mu_1, \mu_2)(r) &:= \begin{cases} \mu_1.\mathrm{toP}(r) & \text{if } \mathrm{rankR}_r(\mu_1.\mathrm{toP}(r)) \le \mathrm{rankR}_r(\mu_2.\mathrm{toP}(r)), \\ \mu_2.\mathrm{toP}(r) & \text{otherwise.} \end{cases}
\end{align*}

\begin{theorem}[Conway--Knuth Lattice Theorem \cite{knuth1976,gusfield1989}]
Let $\mu_1, \mu_2$ be stable matchings of $M$.
\begin{enumerate}
\item The map $\mathrm{joinFun}_M(\mu_1, \mu_2)$ is injective (\texttt{joinFun\_inj}), hence defines a bijective matching $\mu_1 \vee \mu_2 := \mathrm{join}\,M\,\mu_1\,\mu_2$ whose inverse map is $\mathrm{joinR}_M(\mu_1, \mu_2)$ (\texttt{join\_toP}), and $\mu_1 \vee \mu_2$ is stable (\texttt{join\_isStable}).
\item Dually, $\mu_1 \wedge \mu_2 := \mathrm{meet}\,M\,\mu_1\,\mu_2 := (\mathrm{join}\,M^{\mathrm{dual}}\,\mu_1^{\mathrm{symm}}\,\mu_2^{\mathrm{symm}})^{\mathrm{symm}}$ satisfies $(\mu_1 \wedge \mu_2).\mathrm{toR} = \mathrm{meetFun}_M(\mu_1, \mu_2)$ (\texttt{meet\_toR}), $(\mu_1 \wedge \mu_2).\mathrm{toP} = \mathrm{meetR}_M(\mu_1, \mu_2)$ (\texttt{meet\_toP}), and is stable (\texttt{meet\_\allowbreak isStable}).
\item On the subtype $\mathrm{StableMatching}\,M = \{\mu : \mathrm{Matching}\,n \mid \mathrm{IsStable}\,M\,\mu\}$ ordered by $\le_P$, $(\mathrm{StableMatching}\,M, \le_P, \vee, \wedge, \top, \bot)$ is a bounded distributive lattice:
\begin{itemize}
\item $\vee$ is the least upper bound (\texttt{le\_sup\_left}, \texttt{le\_sup\_right}, \texttt{sup\_le}) and $\wedge$ is the greatest lower bound (\texttt{inf\_le\_left}, \texttt{inf\_le\_right}, \texttt{le\_inf});
\item $\top = \mathrm{gsMatching}\,M$ (\texttt{le\_top}) and $\bot = \mathrm{receiverOptimalMatching}\,M$ (\texttt{bot\_le});
\item $a \vee (b \wedge c) = (a \vee b) \wedge (a \vee c)$ (\texttt{sup\_inf\_distrib}) and $a \wedge (b \vee c) = (a \wedge b) \vee (a \wedge c)$ (\texttt{inf\_sup\_distrib}).
\end{itemize}
\end{enumerate}
\end{theorem}
\begin{proof}
For injectivity of $\mathrm{joinFun}$, suppose $\mathrm{joinFun}(p_1) = \mathrm{joinFun}(p_2) = r$ with $p_1 \ne p_2$. Injectivity of $\mu_1.\mathrm{toR}$ and $\mu_2.\mathrm{toR}$ forces one proposer (say $p_1$) to choose $\mu_1.\mathrm{toR}(p_1) = r$ and the other ($p_2$) to choose $\mu_2.\mathrm{toR}(p_2) = r$. Then $p_1$ strictly prefers $r$ to $\mu_2.\mathrm{toR}(p_1)$ while $p_2$ strictly prefers $r$ to $\mu_1.\mathrm{toR}(p_2)$. Stability of $\mu_2$ forces $\mathrm{PrefersR}_M(r, p_2, p_1)$, whereas stability of $\mu_1$ forces $\mathrm{PrefersR}_M(r, p_1, p_2)$, a contradiction.

For \texttt{join\_toP}, if $p = (\mu_1 \vee \mu_2).\mathrm{toP}(r)$ satisfies $p = \mu_1.\mathrm{toP}(r) \ne \mu_2.\mathrm{toP}(r)$, then $p$ strictly prefers $r$ to $\mu_2.\mathrm{toR}(p)$, so stability of $\mu_2$ forces $\mathrm{PrefersR}_M(r, \mu_2.\mathrm{toP}(r), p)$, showing $p = \mathrm{joinR}_M(\mu_1, \mu_2)(r)$ (and symmetrically if $p = \mu_2.\mathrm{toP}(r)$). Stability of $\mu_1 \vee \mu_2$ follows because any $(p, r)$ blocking $\mu_1 \vee \mu_2$ satisfies $\mathrm{PrefersP}_M(p, r, \mu_i.\mathrm{toR}(p))$ for both $i \in \{1, 2\}$, since
\[
\mathrm{rankP}_p((\mu_1 \vee \mu_2).\mathrm{toR}(p)) = \min\bigl(\mathrm{rankP}_p(\mu_1.\mathrm{toR}(p)),\, \mathrm{rankP}_p(\mu_2.\mathrm{toR}(p))\bigr),
\]
and $(\mu_1 \vee \mu_2).\mathrm{toP}(r) \in \{\mu_1.\mathrm{toP}(r), \mu_2.\mathrm{toP}(r)\}$, producing a blocking pair for either $\mu_1$ or $\mu_2$.

Part (2) transfers all three properties of \texttt{join} across \texttt{isStable\_dual\_iff} via $M^{\mathrm{dual}}$. Finally, because \texttt{joinFun\_rank} and \texttt{meetFun\_rank} express proposer ranks as pointwise $\min$ and $\max$ in $\mathbb{N}$, the lattice bounds and both distributive laws reduce directly to the distributive identities of $\min$ and $\max$ on $(\mathbb{N}, \le)$ plus injectivity of $\mathrm{rankP}_p$.
\end{proof}

As a concrete non-triviality check (Section~8 of \texttt{StableMatching.lean}), we formalize the classic $2 \times 2$ market \texttt{market2} in which proposers prefer diagonal partners and receivers prefer off-diagonal partners, proving that \texttt{gsMatching market2 = idMatch2}, \texttt{receiverOptimalMatching market2 = swapMatch2}, and hence $\top \ne \bot$ (\texttt{market2\_gs\_ne\_dual}).

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{StableMatching.lean} (1{,}188 lines, 57{,}488 bytes, 80 theorems, 39 definitions, 4 structures, 1 abbreviation) compile under Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} summarizes the 26 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\scriptsize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Injective $\Rightarrow$ surjective on $\mathrm{Fin}\,n$ & \texttt{fin\_inj\_imp\_surj} & \texttt{propext, Classical.choice, Quot.sound} \\
Surjective $\Rightarrow$ injective on $\mathrm{Fin}\,n$ & \texttt{fin\_surj\_imp\_inj} & \texttt{propext, Classical.choice, Quot.sound} \\
Stability market duality & \texttt{isStable\_dual\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Opposition of interests & \texttt{opposition\_of\_interests} & \texttt{propext, Classical.choice, Quot.sound} \\
Opposition equivalence & \texttt{opposition\_of\_interests\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Unmatched rank bound & \texttt{free\_nextIdx\_lt} & \texttt{propext, Classical.choice, Quot.sound} \\
GS step invariant & \texttt{gsStep\_inv} & \texttt{propext, Classical.choice, Quot.sound} \\
GS measure decrease & \texttt{gsStep\_measure\_lt} & \texttt{propext, Classical.choice, Quot.sound} \\
Gale--Shapley stability & \texttt{gs\_isStable} & \texttt{propext, Classical.choice, Quot.sound} \\
Proposer optimality & \texttt{gs\_proposer\_optimal} & \texttt{propext, Classical.choice, Quot.sound} \\
Best valid partner & \texttt{gs\_best\_valid\_partner} & \texttt{propext, Classical.choice, Quot.sound} \\
Receiver pessimality & \texttt{gs\_receiver\_pessimal} & \texttt{propext, Classical.choice, Quot.sound} \\
Dual GS stability & \texttt{receiverOptimal\_isStable} & \texttt{propext, Classical.choice, Quot.sound} \\
Dual receiver optimality & \texttt{receiverOptimal\_is\_receiver\_optimal} & \texttt{propext, Classical.choice, Quot.sound} \\
Dual proposer pessimality & \texttt{receiverOptimal\_is\_proposer\_pessimal} & \texttt{propext, Classical.choice, Quot.sound} \\
Uniqueness criterion & \texttt{unique\_stable\_iff\_gs\_eq\_dual} & \texttt{propext, Classical.choice, Quot.sound} \\
Conway's join injectivity & \texttt{joinFun\_inj} & \texttt{propext, Classical.choice, Quot.sound} \\
Join inverse characterization & \texttt{join\_toP} & \texttt{propext, Classical.choice, Quot.sound} \\
Conway--Knuth join stability & \texttt{join\_isStable} & \texttt{propext, Classical.choice, Quot.sound} \\
Meet proposer formula & \texttt{meet\_toR} & \texttt{propext, Classical.choice, Quot.sound} \\
Conway--Knuth meet stability & \texttt{meet\_isStable} & \texttt{propext, Classical.choice, Quot.sound} \\
Lattice top bound & \texttt{StableMatching.le\_top} & \texttt{propext, Classical.choice, Quot.sound} \\
Lattice bottom bound & \texttt{StableMatching.bot\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Join-over-meet distributivity & \texttt{StableMatching.sup\_inf\_distrib} & \texttt{propext, Classical.choice, Quot.sound} \\
Meet-over-join distributivity & \texttt{StableMatching.inf\_sup\_distrib} & \texttt{propext, Classical.choice, Quot.sound} \\
$2 \times 2$ distinct extremes & \texttt{market2\_gs\_ne\_dual} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of the 26 audited declarations in \texttt{StableMatching.lean} (namespace \texttt{StableMatching}; verbatim log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}